\documentclass[11pt,letterpaper]{article}
\usepackage[hmargin=1.04in,vmargin=0.96in,footskip=29pt]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{microtype}
\usepackage[hidelinks,bookmarksnumbered]{hyperref}
\hypersetup{pdftitle={Optimal Randomized Online Matching on Tree Metrics},
  pdfauthor={Qian Peng and Peiwei Wu},
  pdfsubject={Irrevocable minimum-cost matching on positively weighted trees},
  pdfkeywords={online metric matching, tree metrics, online transportation, competitive analysis}}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newcommand{\E}{\mathbb E}
\newcommand{\OPT}{\operatorname{OPT}}
\newcommand{\ALG}{\operatorname{ALG}}
\newcommand{\diam}{\operatorname{diam}}
\newcommand{\depth}{\operatorname{dep}}
\newcommand{\ind}{\mathbf 1}
\newcommand{\ceil}[1]{\lceil #1\rceil}
\newcommand{\doi}[2]{\href{https://doi.org/#1}{#2}}
\newcommand{\arxiv}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\title{\LARGE\bfseries Optimal Randomized Online Matching\\[3pt] on Tree Metrics}
\author{Qian Peng\thanks{Corresponding author. \href{mailto:qianpeng@student.unimelb.edu.au}{qianpeng@student.unimelb.edu.au}.} \and Peiwei Wu}
\date{January 1, 2027}

\begin{document}

\maketitle

\begin{abstract}
For online minimum-cost matching on positively weighted trees, we give
a randomized polynomial-time algorithm with competitive ratio
\(O(1+\log n)\) on \(n\) sites and \(O(1+\log k)\) for \(k\) distinct
server locations against an oblivious adversary. Assignments are
immediate and irrevocable, and the bound on expected cost relative to
the offline optimum has no additive term. We impose no restriction on
multiplicities, degree, doubling dimension or aspect ratio. A star
already gives the matching lower bound.

We construct nested partitions by scheduling cuts along root paths.
A drop in the number of descendant sites creates work with a deadline.
Limiting the processing rate bounds the expected cost of separating
each fixed pair. Meeting the deadlines limits how many well-separated
sites can remain in one part. This packing bound lets us pay for a
sequence of local replacements using a single random order of the
servers in that part. On a family of bounded-degree expanders, the same
packing requirement forces some unit edge to incur an expected separation
cost at least quadratic in the logarithm of the number of sites.
\end{abstract}

\section{Introduction}\label{sec:intro}

Four leaves \(a,b,c,d\) of a star are pairwise at distance one, with a
server at each of \(a,b,c\). The first request, at \(d\), costs one
however we serve it. Suppose it takes \(a\). The next request, at
\(a\), takes \(b\), and the last request arrives at \(b\). We pay three.
Sending the first request to \(c\) would have cost just one in total.
Even if the last two requests are drawn in advance as a uniform ordered
pair of distinct occupied leaves, every rule pays at least
\(1+1/3+1/2\) in expectation.

One shortage has moved twice. On the star it suffices to count the
moves. On a weighted tree a move might take us just across a fork or
all the way down a long branch. We group nearby servers at several
scales. The point is to pay for the whole sequence of moves within a
part, rather than charge its diameter anew for every move.

\subsection{Model and result}

Let \(X\) consist of \(n\) sites in a finite tree with positive edge lengths
and path metric \(d\). Sites can be internal vertices, and the tree may
contain other vertices. There are \(m\) distinct server labels at known
sites \(s_1,\ldots,s_m\), occupying \(k\) distinct locations.

At each arrival \(x_t\) the algorithm must irrevocably choose an unused label \(i_t\)
and pay \(d(x_t,s_{i_t})\). For an input \(\sigma=(x_1,\ldots,x_T)\), \(T\le m\), write
\[
 \ALG(\sigma)=\sum_{t=1}^T d(x_t,s_{i_t}),\qquad
 \OPT(\sigma)=\min_{\pi:\{1,\ldots,T\}\hookrightarrow\{1,\ldots,m\}}
                  \sum_{t=1}^T d(x_t,s_{\pi(t)}).
\]
The adversary is oblivious. It fixes the entire list independently of the
randomness, and the algorithm need not know \(T\). Coincident labels are
equivalent to integral site capacities in online transportation. We use
base-two logarithms except for \(\ln\).

\begin{theorem}\label{thm:main}
There is an absolute constant \(c\) and a randomized integral online
algorithm with zero recourse such that, for every such placement and list,
\[
              \E\ALG(\sigma)\le c(1+\log k)\,\OPT(\sigma)
              \qquad (k\ge 1).
\]
In particular the ratio is \(O(1+\log n)\). The first bound needs only
the tree metric on the server locations and the distances from each arriving
request to them. Given site distances, the number of fair bits,
exact arithmetic operations and comparisons is polynomial in \(n+m\).
For rational input the bit complexity is polynomial in the input size.
The worst-case order in \(k\) is optimal.
\end{theorem}

Since \(k\le m\), the ratio is also \(O(1+\log m)\) in the total number
of servers. There is no additive term, even for lists that stop early.
In particular, if \(\OPT=0\), the algorithm pays zero on
every random tape. With no servers only the empty list is feasible. At a
single server location every feasible assignment is optimal.

\subsection{Comparison with earlier bounds}

Consider first the case of one server at each of \(k\) locations.
Meyerson, Nanavati and Poplawski~\cite{MNP} gave a randomized
\(O(\log^3 k)\) bound and the uniform-metric lower bound.
Bansal, Buchbinder, Gupta and Naor
(\href{https://doi.org/10.1007/978-3-540-75520-3_47}{ESA 2007},
\emph{Algorithmica} 2014~\cite{BBGN}) obtained \(O(\log k)\) on
\(2\)-hierarchically separated trees (\(2\)-HSTs), formulated on the leaves of a
leveled tree whose sibling edges have equal lengths decreasing by at least a
factor of two down each root-to-leaf path. The randomized embedding of Fakcharoenphol, Rao and
Talwar~\cite{FRT} costs another \(O(\log k)\) in expected stretch, giving
\(O(\log^2 k)\) on general metrics. Even when the input is a tree, a long
path of unit edges need not have this separation of scales.
Theorem~\ref{thm:main} saves a logarithm on arbitrary weighted trees by
constructing the partitions directly on the input tree.

Gupta and Lewi~\cite{GL} proved \(O(\log k)\) on the line and, more
generally, in constant doubling dimension. Already on a unit star with
\(k\) leaves the unit ball about the center requires at least \(k\) balls
of radius \(1/2\) to cover it. On the line a bound of
\(O(\sqrt{\log m})\) is known in terms of server copies~\cite{GR,PW}.
For capacitated HST leaf metrics, Gor, Roy and
Varadarajan~\cite[Appendix D]{GRV} describe an \(O(\log k)\) bound in
terms of distinct locations.

For general metrics, Harada~\cite{Harada} obtains
\(O((\log k/\log\log k)^2)\) in terms of locations by pricing a virtual
assignment of excess requests. Benenson~\cite{Benenson} obtains
\((\log m)^{4/3+o(1)}\) in terms of copies. Our local rule builds on
Benenson's completion of the union of the children's choices with
privately priced labels~\cite[\S 7, Lemma~7]{Benenson}. We use the same
three update cases and potential, differentiating the price of the
extra labels in the coordinate of the entering label.

The difference lies in how we price a replacement. The tree partitions
let us use centers that need not be nested, with coefficients and a
truncated density chosen to match the packing bound. We give the full
argument below. A logarithmic ratio on unrestricted metrics remains open.

\subsection{Two requirements on the same partition}\label{sec:idea}

For now the set \(X\) of possible sites is known and its minimum nonzero
distance is one. We assume \(n\ge2\) and put \(K=\ceil{\log n}\).
A number is dyadic if it is \(2^j\) for some integer \(j\).
We successively refine \(X\) at decreasing dyadic values \(H\). A node
\(V\) at level \(H\) is a part \emph{before} that split. Its children are
the parts it contains just afterwards. Write \(I_H(x,y)\) for the indicator
that \(x,y\) are in different parts \emph{after} the split, including all
previous refinements. We want
\begin{equation}\label{eq:pairgoal}
                 \E\sum_H H I_H(x,y)=O(K)d(x,y)
                 \quad\text{for each fixed pair }x,y.
\end{equation}
Each unit of excess demand in a child forces an offline match out of
that child. If we can serve the excess for \(O(H)\) per unit in expectation,
we can sum \eqref{eq:pairgoal} over the pairs of a fixed offline optimum.

Why should \(H\) suffice for a whole sequence of replacements like the one
on the star? Let \(N_r(V)\) be the largest number of points in \(V\) at
mutual distances strictly greater than \(r\). The local ordering will cost
at most a constant times
\begin{equation}\label{eq:entropy}
 \left(\sum_{\substack{r\ {\rm dyadic}\\1/2\le r\le 8H}}
                 \sqrt{r\log(2N_r(V))}\right)^2
\end{equation}
per unit, in addition to the diameter. The bound \(N_r(V)\le n\) alone
gives \(O(KH)\). To obtain \(O(H)\), we prove the stronger estimate
\begin{equation}\label{eq:goalpack}
 \log N_r(V)\le O\left(1+\log_+(H/r)+
                         \min\{K,H^2/(Kr^2)\}\right),
 \qquad \log_+ u=\max\{0,\log u\}.
\end{equation}
The two terms in the minimum agree at \(r=H/K\). After multiplying by
\(r\) and taking the square root, their minimum decreases geometrically
on both sides of this radius.

The two estimates come from a single schedule, computed before any
requests arrive. Time is depth along a root path. When the number of
descendant sites drops by \(q\) bits in an interval of length \(\rho\),
we schedule about \(\rho\sqrt{Kq}\) units of work in the next interval.
If a segment of a root path carries the entire work \(W\ge 1/4\) of
such a job, it must contain a cut at level \(W\). Bounding the service
rate gives \eqref{eq:pairgoal}. Conversely, the deadlines tell us how
few bits an uncut segment can have lost away from its endpoint. This
restriction on branching gives \eqref{eq:goalpack}.

\section{Scheduling cuts along root paths}\label{sec:schedule}

Two root paths must agree on how to cut the edges they share.
We work on the minimal subtree spanning \(X\), rooted at a site \(o\),
with non-site vertices of degree two suppressed. It has \(M<2n\) edges:
every leaf is a site and every non-site vertex contributes at least one
to \(\sum_v(\deg v-2)=-2\). We view the edges as closed intervals joined
at their endpoints, write \(\depth(v)=d(o,v)\) and set
\[
 L=\ceil{\log\diam X},\qquad D=2^L,\qquad P=2^{\ceil{\log K}} .
\]
Every point has depth at most \(D\). For any point \(v\), let \(s(v)\)
count the sites below it, including \(v\) itself if it is a site. In an
edge interior this equals the count at the child endpoint. Define
\(\ell(v)=\ceil{\log s(v)}\).

\subsection{Releases and deadlines}

We record the loss of descendants as we follow a path away from the
root. Each parent--child edge \(uv\) carries a mark of size
\(\ell(u)-\ell(v)\) at depth \(\depth(u)\). A path sees only the mark on
its own outgoing edge. These nonnegative integers telescope to at most \(K\).

For every dyadic length \(1/32\le\rho\le D\), use the cells
\([a,a+\rho)\) for \(a=0,\rho,2\rho,\ldots\).
If the total mark size \(q\) in a cell is positive, release a job at
\(a+\rho\) with deadline \(a+2\rho\) and work
\begin{equation}\label{eq:job}
 W=\rho p(q),\qquad
 p(q)=\min\{2^h:h\in\mathbb Z,\ 2^{2h}\ge Kq\}.
\end{equation}
Thus \(\sqrt{Kq}\le p(q)<2\sqrt{Kq}\) and \(p(q)\le P\).
For the pathwise analysis continue the depth coordinate past a leaf
with no further marks. Serve pending jobs at speed \(8K\), always giving
priority to the earliest deadline, with smaller \(\rho\) first in a tie.
A new release can interrupt a job. Idle time is allowed only when there is no work pending.

For example, marks in \([3,4)\) contribute both to a unit cell and to
the cell \([2,4)\). Both jobs are released at depth four. The first
must finish by five, while the second has until six. This freedom
to delay the longer job matters when many cells end at the same depth
(Section~\ref{sec:uniform}).

\begin{lemma}\label{lem:edf}
Every job meets its deadline. On a common prefix of two root paths, the
schedules agree.
\end{lemma}
\begin{proof}
Fix an interval of length \(T>0\). We bound the work that must be done
in this interval, counting jobs whose entire service windows lie in it.
For fixed \(\rho\le T\) the windows are disjoint up to endpoints, so at
most \(T/\rho\) qualify. Their generating cells are also disjoint, hence
their \(q\)'s sum to at most \(K\). Cauchy--Schwarz bounds their work by
\[
 2\rho\sqrt K\sum\sqrt q
       \le 2\rho\sqrt K\sqrt{(T/\rho)K}
       =2K\sqrt{T\rho}.
\]
Summing over dyadic \(\rho\le T\) gives at most
\(2KT/(1-2^{-1/2})<8KT\).

Suppose a deadline \(b\) is missed. Consider the longest interval ending
at \(b\) devoted entirely to jobs due by \(b\). The schedule has finitely
many events, so this interval is well defined. No such job could have
been pending just before the interval began: it would have taken priority
over any other work or idle time. Thus the jobs served in the interval
and those still owed service at \(b\) have their windows inside it. Their
combined work exceeds the available service, contrary to the bound above.

A release at depth \(t\) depends only on marks strictly before \(t\).
In particular, a mark at a branch cannot affect service on the incoming
edge. The two paths have the same releases and tie rule up to the branch,
so we can record that service once and copy the pending jobs to each
outgoing edge. A job may finish separately on several continuations;
the speed bound applies on each edge.
\end{proof}

\subsection{Shifts and the cost of separating a pair}

We use the schedule to assign a different length to each edge at each
split level. The levels run from \(H_{\max}=2PD\) down to \(1/4\) in
consecutive dyadic steps. For an edge \(e\) of length \(d_e\), let
\(w_H(e)\) be the amount processed on \(e\) for jobs of \emph{total} work
\(W\) equal to \(H\). Jobs with \(W<1/4\) still receive service, but neither
that service nor service beyond a leaf contributes to \(w_H(e)\) or
forces a cut. We define
\begin{equation}\label{eq:edge}
 L_H(e)=w_H(e)+d_e\ind_{\{d_e\ge H/(8M)\}},\qquad
                     \sum_H w_H(e)\le8K d_e .
\end{equation}
The second term keeps diameters small. Its cutoff prevents a short
edge from contributing its length at every larger level. Write \(A_H(v)\)
for the sum of \(L_H\) along the root path to \(v\).

At each level we draw a uniform shift \(U_H\) in \([0,1)\), independently
across levels. The \emph{same} shift applies throughout the tree. An
edge is marked for deletion if its endpoints have different integers
\[
                        \left\lfloor A_H(v)/H+U_H\right\rfloor .
\]
We test every original edge at every level. Starting with \(X\), we
refine by the connected components left after all deletions so far,
discarding components with no sites. It is connectivity that matters:
two sites on different branches can have the same integer even after
a cut separates them. We retain unary nodes, even for repeated site sets.

\begin{lemma}\label{lem:separate}
Each node just before split \(H\) has diameter at most \(8H\). Just
afterwards each part has diameter at most \(9H/4\), so the final parts
are singletons. For every fixed \(x,y\in X\),
\begin{equation}\label{eq:pair}
                 \E\sum_H H I_H(x,y)\le30K d(x,y).
\end{equation}
\end{lemma}
\begin{proof}
If \(x,y\) are still together after a split, the level integer is
constant along their path. On either arm from their lowest common
ancestor, the \(L_H\)-length is therefore less than \(H\). The discarded
base lengths on each arm sum to at most \(M H/(8M)=H/8\). The two arms
together give \(9H/4\), less than one at \(H=1/4\). Before a split we use
the bound from level \(2H\), or the original diameter at the top.

For the expectation we need only the marginal probability of marking
\(e\). A uniform shift gives \(\min\{1,L_H(e)/H\}\), so by \eqref{eq:edge},
\begin{align}
 \sum_H H\Pr(e\text{ marked at }H)
 &\le 8K d_e+\sum_{H\le8Md_e}\min\{H,d_e\}
 \le 15K d_e .\label{eq:edgeprob}
\end{align}
The levels through \(d_e\) sum to at most \(2d_e\). Above \(d_e\)
there are at most \(K+4\) contributing levels since \(M<2n\), and
\(9K+6\le15K\). A deletion on the \(x,y\) path at \(G\) contributes
at most \(\sum_{H\le G}H\le2G\) to the refined sum. Summing
\eqref{eq:edgeprob} along that path proves \eqref{eq:pair}.
\end{proof}

\section{Packing inside a surviving component}\label{sec:packing}

The service rate bounded the cost of cuts. We now use the deadlines
in the opposite direction: a segment that escaped a cut cannot have
carried a whole job at that level. This holds for every choice of shifts.

\begin{lemma}\label{lem:pack}
For a node \(V\) just before split \(H\) and a dyadic radius
\(1/2\le r\le8H\),
\begin{equation}\label{eq:pack}
 N_r(V)\le\min\left\{n,\ (1+32H/r)\,2^{1+2048H^2/(Kr^2)}\right\}.
\end{equation}
\end{lemma}
\begin{proof}
Let \(a\) be the lowest common ancestor of \(V\). For \(x\in V\) the
segment \([a,x]\) lies in the subtree spanned by \(V\), and therefore
survived every level \(G>H\). In particular
\(A_G(x)-A_G(a)<G\). Also \(d(a,x)\le\diam V\), since the segment
lies on a path from \(x\) to another site of \(V\) unless it is empty.

Consider a cell on the path to \(x\) with a positive mark on \([a,x)\).
If the next cell ends by \(x\), the entire service window lies in
\([a,x]\): the release is after the mark. If \(W>H\), the dyadic level
\(G=W\) occurs in the hierarchy since \(W\le PD\). By Lemma~\ref{lem:edf}
the segment would carry at least \(G\) units of \(L_G\)-length, contradicting
survival. Thus \(W\le H\), which implies
\begin{equation}\label{eq:cell}
                       q\le H^2/(K\rho^2).
\end{equation}

This holds for the whole cell even when some marks precede \(a\).
To leave room for service we count only marks on \([a,x)\) at distance
at least \(r/4\) from \(x\). We group the distances into intervals
\([u,2u)\), where \(u=2^i r/4\) and \(i\ge0\). For a nonempty group the
cell length \(\rho=u/4\) lies between \(1/32\) and \(D\). The group meets
at most five cells. Each deadline falls at most \(2\rho\) past a
contributing mark, hence before \(x\). Summing \eqref{eq:cell} over the
groups bounds the total mark size by
\begin{equation}\label{eq:loss}
 5\cdot16^2\sum_{i\ge0}4^{-i}\frac{H^2}{Kr^2}
       \le \frac{2048H^2}{Kr^2}=:B_r .
\end{equation}
When \(d(a,x)\ge r/4\), take \(v_x\) exactly \(r/4\) above \(x\).
The loss \(\ell(a)-\ell(v_x)\) is covered by the counted marks, including
the mark at the start of the last edge if \(v_x\) is interior to it.
Removing the ceilings therefore gives
\begin{equation}\label{eq:desc}
                     s(v_x)\ge 2^{-1-B_r}s(a).
\end{equation}

We sort an \(r\)-separated set in \(V\) into half-open bins by distance
below \(a\), each of width \(r/4\). The first bin has at most
one site. In any other bin the descendant sets of the \(v_x\)'s are
disjoint. Otherwise two of the ancestors would be comparable, at
distance less than \(r/4\), which would give \(d(x,y)<3r/4\).
By \eqref{eq:desc}, at most \(2^{1+B_r}\) sites fit in each bin.
There are at most \(1+32H/r\) bins by Lemma~\ref{lem:separate}.
\end{proof}

\subsection{Centers and the price range}

We will price nearby servers together. At each node \(V\) the radii are
\(r_j=8H\,2^{-j}\) for \(0\le j\le J\), ending at \(r_J=1/2\). At radius
\(r_j\) we scan \(V\) in a fixed order, keeping a site if it is farther
than \(r_j\) from every earlier center. Each site \(x\) goes to a nearest
retained center \(o_j(x)\), with ties broken in the fixed order.
Maximality gives \(d(x,o_j(x))\le r_j\). The assignments need not be
nested. The number \(N_j\) of centers satisfies, by Lemma~\ref{lem:pack},
\begin{equation}\label{eq:net}
          N_j\le\min\{n,(1+4\cdot2^j)2^{1+32\cdot4^j/K}\}.
\end{equation}
At the last radius every site is a center. At the first index where two
sites have different centers, their distance is at most \(4r_j\), by
their preceding common center or the diameter bound if \(j=0\). Hence
\begin{equation}\label{eq:dist}
 d(x,y)\le4\sum_{j=0}^J r_j\ind_{\{o_j(x)\ne o_j(y)\}}.
\end{equation}

The following parameters determine the price range at \(V\):
\begin{equation}\label{eq:params}
 b_j=32(1+\ceil{\log N_j}),\qquad
 c_j=\min\{2^h:h\in\mathbb Z,\ 2^{2h}\ge r_j b_j\},\qquad
 C=\sum_{j=0}^J c_j .
\end{equation}
\begin{lemma}\label{lem:range}
At every node, \(\sum_j r_j b_j/c_j\le C\) and \(C\le2^{13}\sqrt H\).
\end{lemma}
\begin{proof}
The first claim follows by squaring each rounded coefficient. By \eqref{eq:net},
\(b_j\le64K\) and \(b_j\le32(j+6+32\cdot4^j/K)\).
The first bound controls the fine scales and the second the coarse ones. Together they give
\[
 \sum_j\sqrt{r_j b_j}\le128\sqrt H\left(
   \sum_{j\ge0}2^{-j/2}\sqrt{1+j}
   +\sum_{j\ge0}\min\left\{\sqrt{2^j/K},\sqrt{K/2^j}\right\}\right).
\]
Since \(2^{-1/2}\le3/4\) and \(\sqrt{1+j}\le1+j\), the first series is
at most \(16\). Splitting the second at \(2^j=K\) gives two geometric
sums of at most \(4\) each. The claim follows from \(c_j<2\sqrt{r_jb_j}\).
\end{proof}

\section{From local orders to irrevocable assignments}\label{sec:completion}

A child may claim a label that its parent has already reserved for a
shortage elsewhere. How can the parent honor that claim without undoing
an assignment? Suppose the four leaves of the opening example are the
children of the root, whose order is \(a,b,c\). The request at \(d\) puts
\(a\) in the root set. When the child at \(a\) claims that label, the root
keeps \(a\) and adds \(b\). The claim at \(b\) then adds \(c\). The answers
\(a,b,c\) are the successive differences of the root sets. Earlier
assignments stand.

We use Benenson's completion rule~\cite[\S 7, Lemma~7]{Benenson} at
each node. The centers and the coefficients in \eqref{eq:params} determine
how much of the random price two nearby servers share.

\subsection{The online rule}

Before the first request we construct the hierarchy and its centers.
At each node \(V\) before a split we draw one independent variable
\(z_{jo}\) per radius and center, with density on \([0,1]\)
\begin{equation}\label{eq:density}
 f_b(z)=\frac{(1-z/2)^b}{2(1-2^{-b-1})/(b+1)},\qquad b=b_j .
\end{equation}
Draws at different nodes are independent as well. Within \(V\) we rank
the labels by increasing price
\begin{equation}\label{eq:price}
                p_V(i)=-\sum_{j=0}^J c_j z_{j,o_j(s_i)}\in[-C,0],
\end{equation}
breaking ties by label index. The same orders are used throughout the
input. Section~\ref{sec:implementation} replaces these continuous draws
by bounded fair-bit sampling.

Write \(S(V)=\{i:s_i\in V\}\), \(m(V)=|S(V)|\), and let \(d_t(V)\)
be the number of requests in \(V\) through time \(t\). Starting with
empty sets, maintain
\[
       T_t(V)\subseteq S(V),\qquad |T_t(V)|=\min\{d_t(V),m(V)\}.
\]
A final leaf uses the first labels in index order. An internal node
starts with \(F_t(V)=\bigcup_{U\text{ child of }V}T_t(U)\) and fills
the remaining places with the cheapest labels of \(S(V)\setminus
F_t(V)\). We call these added labels \emph{extras}. The union fits:
the sum of the child minima is at most the minimum of the two sums.
A node is \emph{saturated} once \(T_t(V)=S(V)\).

An arrival changes sets only along the path from its leaf to the root.
We update them in that order. Only the root commits a server, giving
the request the unique label just added to its set.

\begin{lemma}\label{lem:nesting}
For all \(t,V\) we have \(T_{t-1}(V)\subseteq T_t(V)\). The rule
commits exactly one previously unused label per request.
\end{lemma}
\begin{proof}
The leaf sets are nested by index order, and a saturated node keeps
every label. At an unsaturated node on the update path the target size
increases by one. Only one child is on the path, so by induction the
union gains at most one label. Calling a label in
\(S(V)\setminus T_{t-1}(V)\) an outside label, we have three cases.
\begin{enumerate}
\setlength{\itemsep}{2pt}
\item If the union does not grow, the cheapest outside label becomes
an extra. This is an \emph{insertion}.
\item If the union gains an outside label, the node gains that same
label and the extras stay unchanged.
\item If the union gains a former extra \(i'\), the node retains it as
part of the union. The cheapest outside label \(i\) becomes an extra.
This is a \emph{replacement} of \(i'\) by \(i\).
\end{enumerate}
In each case the retained extras precede every remaining outside label,
so these are precisely the prescribed completions. The root has capacity
\(m\), hence gains one label at every feasible arrival.
\end{proof}

\subsection{What a node pays}

Let \(d_*(V)=d_T(V)\) and define the total excess of the children by
\[
               B(V)=\sum_{U\text{ child of }V}(d_*(U)-m(U))_+,
               \qquad u_+=\max\{u,0\}.
\]
The algorithm never needs these final counts. An insertion occurs only
when a request finds its child already saturated, so there are at most
\(B(V)\) insertions. At a node of level \(H\) we charge
\begin{equation}\label{eq:charge}
 Q(V)=8H\,\#\{\text{insertions at }V\}
      +\sum_{\text{replacements }i'\to i\text{ at }V}d(s_{i'},s_i).
\end{equation}
On every realization,
\begin{equation}\label{eq:trace}
                         \ALG\le\sum_{V\text{ internal}}Q(V).
\end{equation}
To see this, follow the new root label back down the request path.
In case 2 the label came from the child unchanged. In case 3 we
continue with \(i'\), paying \(d(s_{i'},s_i)\) for the change. In case 1
we stop: the request and the new label both lie in the node, at
distance at most \(8H\). At a leaf the terminal distance is zero.
The triangle inequality now gives \eqref{eq:trace}; any updates charged
below the stopping point only increase the right-hand side.

\section{Expected cost of a replacement sequence}\label{sec:prices}

One insertion can lead to many replacements. At a node \(V\) we
condition on the hierarchy and the orders of its descendants. Since
the input is fixed, we now know the entire sequence of child unions,
including each entering label, before drawing the prices at \(V\).
Although the replacement may depend on every price, we can choose
the coordinate of differentiation from the entering label alone.

\begin{lemma}\label{lem:local}
Conditionally on the hierarchy and the descendant orders,
\[
                         \E Q(V)\le 2^{30}H B(V).
\]
\end{lemma}
\begin{proof}
We track the total price of the extras. Write \(p=p_V\) and
\(A_t=\sum_{i\in T_t(V)\setminus F_t(V)}p(i)\). Let \(\mathcal G\) consist of
the times when the union gains a label \(i'_t\) and the node was
unsaturated just before the gain, including a gain that fills the node.
Our conditioning fixes \(\mathcal G\). For \(t\in\mathcal G\) let
\(Y_t=A_t-A_{t-1}\). It is zero in case 2 and
\(p(i)-p(i'_t)\ge0\) in case 3. An insertion decreases \(A\) by at most
\(C\). After saturation any union gain removes a nonpositive summand
from \(A\), so cannot decrease it. Since \(A_0=0\) and \(A_T\le0\),
\begin{equation}\label{eq:rises}
             0\le\sum_{t\in\mathcal G}Y_t\le C B(V)
\end{equation}
for every choice of the coordinates, including their endpoints.

Fix \(j\) and vary only the entering coordinate \(z=z_{j,o_j(s_{i'_t})}\).
The total \(A_t\) is the minimum of finitely many affine forms, one for
each set of extras of the prescribed size outside the union. The same
holds at the preceding prefix. Thus \(Y_t\) is continuous
and piecewise affine. Except at finitely many breakpoints,
\begin{equation}\label{eq:deriv}
 \frac{\partial Y_t}{\partial z}
   =c_j\ind_{\{\text{replacement }i'_t\to i,\
                 o_j(s_{i'_t})\ne o_j(s_i)\}} .
\end{equation}
In fact the unchanged extras cancel. The removed term has slope
\(-c_j\), and the new term has slope \(-c_j\) or zero according to its
center. In case 2 the extras do not change. Affine forms tied throughout
an interval have equal slopes, so the tie rule does not affect the identity.

For any continuous nonnegative piecewise affine \(Y\) on \([0,1]\)
with finitely many pieces, integration by parts gives
\begin{equation}\label{eq:ibp}
 \int_0^1 Y'(z) f_b(z)\,dz
       \le b\int_0^1 Y(z)f_b(z)\,dz+f_b(1)Y(1).
\end{equation}
Indeed \(-f_b'/f_b=b/(2-z)\le b\) and the lower boundary term is
nonpositive. Also \(f_b(1)\le(b+1)2^{-b}\), so
\(N_j f_{b_j}(1)\le b_j\) by \(N_j\le2^{b_j/32}\) and \(b_j\ge32\).

We apply \eqref{eq:ibp} to each \(Y_t\) in its entering coordinate and
average over the others. Summed over \(\mathcal G\), the integral terms
on the right cost at most \(b_j C B(V)\) by \eqref{eq:rises}.
The boundary terms need more care: different times can use different
faces. Grouping by the entering center \(o\) puts every evaluation in
one group on the same face \(z_{jo}=1\). There the unweighted group sum
is at most \(C B(V)\) by nonnegativity and \eqref{eq:rises}. Weighting
and summing over the \(N_j\) faces costs at most another \(b_j C B(V)\).
By \eqref{eq:deriv} the expected number of replacements between distinct
centers at radius \(r_j\) is therefore at most \(2b_j C B(V)/c_j\).

By \eqref{eq:dist} the expected replacement cost is at most
\(8 C B(V)\sum_j r_j b_j/c_j\le8C^2 B(V)\). Including insertions and
using Lemma~\ref{lem:range} gives the result since
\(8+8\cdot2^{26}<2^{30}\).
\end{proof}

\subsection{Charging a fixed optimum}\label{sec:charging}

Fix a cheapest injection \(\pi\) independently of all random choices.
For every child \(U\), at most \(m(U)\) of its requests can be matched
inside \(U\). Summing over the disjoint children at one level gives
\begin{equation}\label{eq:excess}
 \sum_{V\text{ at }H}B(V)
       \le \sum_{t=1}^T I_H(x_t,s_{\pi(t)}).
\end{equation}
Even a match leaving the parent is counted only at its request end.
We need no equality between total demand and supply. By \eqref{eq:trace}
and Lemma~\ref{lem:local} we can charge the excess in \eqref{eq:excess}
at each level, then apply Lemma~\ref{lem:separate} to each offline pair:
\begin{equation}\label{eq:ideal}
 \E\ALG\le2^{30}\sum_{t=1}^T\E\sum_H H I_H(x_t,s_{\pi(t)})
        \le 2^{35} K\,\OPT .
\end{equation}
In particular the pair estimate is applied only to fixed endpoints.
If \(\OPT=0\), no leaf is over capacity. Every gain then propagates
unchanged from that leaf on every draw.

\section{Finite sampling and polynomial time}\label{sec:implementation}

The rule so far uses continuous random variables and a number of scales
that depends on the aspect ratio. We first replace the random draws by
finite ones on a rational tree. We then split at large gaps in the
distances to bound the number of scales even for arbitrary real lengths.

\subsection{Computing the hierarchy}

We need not be given the branching vertices. For sites \(x,y\) the
common prefix of the paths from \(o\) to \(x,y\) has length
\[
                 (d(o,x)+d(o,y)-d(x,y))/2 .
\]
Starting at \(o\), we insert one path at a time. In any realizing tree
the new path meets the union of the earlier paths in the longest prefix
it shares with any one of them. Thus we need only subdivide at the end
of that prefix if necessary and append the remaining length if positive.
This reconstructs the tree by induction, even when the new site lies
on a path already present.

Most cells along a long edge can be empty. For each root-to-vertex
path and length \(\rho\), the integer parts of the mark depths divided
by \(\rho\) identify the occupied cells. There are at most \(M(L+6)\)
jobs on a path. We simulate releases and completions, skipping idle
gaps, and integrate service up to the vertex. By Lemma~\ref{lem:edf}
we may subtract the integrals at the endpoints of an edge even if the
two simulations have different lists of future jobs.

Releases and job amounts have common denominator dividing \(32\).
At speed \(8K\), releases and completion times lie on the grid of step
\(1/(32\cdot8K)\), as follows by tracking work in units of \(1/32\).
Truncation at a vertex uses its rational depth. All these numbers have
polynomial bit length. Sums of input rationals can use the product of
their denominators, and \(L\) is polynomial in the input bit length.
Set
\[
              N=n+m+L+32,\qquad h=N^3,\qquad \delta=2^{-h}.
\]
There are at most \(N\) split levels, at most \(n\) nodes per level
and at most \(N\) radii in a node. The centers and sets can be computed
by direct scans.

\subsection{A finite source of randomness}\label{sec:bits}

For shifts, \(h\) fair bits per level give a uniform sample from
\(0,\delta,\ldots,1-\delta\). The shifts that mark a given edge form an
interval on the unit circle or the full circle. Hence the probability
of marking it increases by at most \(\delta\). The packing and diameter
bounds hold for every shift. For distinct sites the extra charge in
the proof of \eqref{eq:pair} is at most
\[
             2M\delta\sum_H H\le4M H_{\max}\delta\le1\le d(x,y),
\]
since \(M<2n\), \(H_{\max}\le2^N\) and \(N\ge34\). Identical sites
never separate. Thus \(31K\) replaces \(30K\) in \eqref{eq:pair}.

For a private price, rounding matters only if it changes the order.
For each draw of parameter \(b\) we sample a fresh uniform quantile \(u\)
on the mesh of step \(\delta^2\) in \([0,1)\) and return the multiple \(z\) of \(\delta\) satisfying
\begin{equation}\label{eq:cdf}
 F_b(z)\le u<F_b(z+\delta),\qquad
 F_b(v)=\frac{1-(1-v/2)^{b+1}}{1-2^{-b-1}} .
\end{equation}
This is the distribution function of \eqref{eq:density}. Binary search
uses \(O(h)\) comparisons. All powers at the dyadic arguments have
polynomial bit length since \(b\le64K\).

We compare the orders at one node conditional on the hierarchy and
the descendant orders, which may already use finite sampling. We couple
each ideal uniform quantile to its rounding down to the \(\delta^2\) mesh.
The probability of changing intervals in \eqref{eq:cdf} is at most
\(\delta\): there are fewer than \(1/\delta\) internal boundaries, and only
quantiles within \(\delta^2\) above a boundary can cross it.
When the intervals agree, the draw changes by at most \(\delta\).
Agreement in each of the at most \(N^2\) coordinates therefore limits
the change in each price to \(C\delta\).

For two different sites, condition on all ideal draws except the last
radius draw of one site. Their last centers differ, so the price
difference has absolute slope \(c_J\ge4\) in that coordinate. The
draw has density at most \(b_J+1\le65K\). A price difference within
\(2C\delta\) of zero restricts the draw to an interval of length at most
\(4C\delta/c_J\le C\delta\), hence has probability at most \(65K C\delta\).
This estimate uses the original density, without conditioning on the
success of the coupling. Labels at the same site always tie. A union
bound shows that the probability of a different order is at most
\begin{equation}\label{eq:mesh}
 N^2(1+65K C)\delta\le2^{-N}\le1/\max\{1,m\},
\end{equation}
using \(C\le2^{13}\sqrt{H_{\max}}\le2^{2N}\).

A change of order can affect the whole list, but at this node each
request incurs at most one charge, at most \(8H\). If \(B(V)=0\), neither
order produces any insertions or replacements. Otherwise \(B(V)\ge1\),
so even charging the whole list on disagreement adds at most \(8H B(V)\)
in conditional expectation by \eqref{eq:mesh}. This holds for every
choice of descendant orders. Thus Lemma~\ref{lem:local} holds with
\(2^{31}\) for finite draws. With the mesh shifts and \eqref{eq:excess} we get
\begin{equation}\label{eq:finite}
                        \E\ALG\le2^{36}K\,\OPT .
\end{equation}
The precision loss is paid only where there is excess demand. No
small positive lower bound on the original optimum is needed.

\subsection{Removing the aspect ratio from the operation count}\label{sec:gaps}

Across a large gap in the distances we can choose a destination cluster
before choosing a server in it. A request routed into a cluster from
outside may still cost the full diameter of the cluster. The gap makes
that diameter small compared with the trip into the cluster, so we can
afford to pay it even if the local choice is poor.

\begin{lemma}\label{lem:gaps}
On \(n\ge2\) known tree sites with arbitrary positive distances, a
ratio at most \(2^{40}K\) is attainable with polynomially many exact
arithmetic operations, comparisons and fair bits in \(n+m\), independently
of the distance range.
\end{lemma}
\begin{proof}
We split recursively at gaps of ratio greater than \(R=2^{43}n^2\).
For a nonsingleton set \(V\) we look in the increasing list of distinct
positive distances for the \emph{last} consecutive pair \(b<a\) with \(a>Rb\).
If one exists, the children are the classes of \(d(x,y)\le b\). This is
an equivalence relation since \(2b<a\) and no intermediate distance occurs.
Otherwise the children are singletons. Every split has at least two
children, each of diameter at most \(1/R\) times any distance between
children. The reason for using the last gap is that one representative
per child gives a metric of aspect ratio at most \(R^{n^2}\): above that
gap all successive ratios are at most \(R\).

At \(V\) we run a separate instance of \eqref{eq:finite} on the representatives,
with one slot per server in the corresponding child. To obtain rational
input we scale the minimum representative distance to one, reconstruct
the tree and round each edge length up to a multiple of \(1/M_V\), where
\(M_V\) is the number of edges. Even a path using every edge gains at
most one in length, so no distance more than doubles. Binary search up
to \(M_V R^{n^2}+1\) finds the integer numerators by exact comparisons.
The rational input has polynomial bit length and the logarithm of its
aspect ratio is \(O(n^2\log R)\). Since rounding never contracts a
distance, we lose the factor of two only on the optimum. The local
ratio in the original representative metric is thus at most \(\alpha=2^{37}K\).

Routing starts at the root. At \(V\) the local request is the representative
of the child containing the original request \(x\) if \(x\in V\), and the
first child representative in a fixed order otherwise. The selected slot
determines the next child. Only a singleton commits an actual unused
label. The parent's slot counts bound arrivals at each child by its
capacity, so empty subtrees receive nothing. The instances use independent
randomness. In particular, the list seen at \(V\) depends only on the input
and decisions made by its ancestors.

Write \(A_V,O_V\) for the cost and optimum of that list in the original
representative distances. For each actual pair \(x,y\) with \(x\ne y\),
consider the first split separating them. The request is routed through
that node to the child of \(y\). Replacing the endpoints by representatives
moves each by at most \(d(x,y)/R\). The local cost there is at least
\((1-2/R)d(x,y)\), so \(\ALG\le2\sum_V A_V\).

The lists defining \(O_V\) depend on the routing, so we compare them
with one fixed global optimum. For every request that reaches \(V\) with
both optimal endpoints in \(V\), we reserve the slot of its optimal
label. The reserved slots are distinct. Such a pair costs nothing when
its endpoints share a child, and can cost at most twice its original
distance at the first split separating them. Below that split it cannot
be reserved again. We complete the local injection arbitrarily, paying
at most \(\diam V\) for each remaining request. It either entered \(V\)
from outside on its actual trip or started in \(V\) and leaves it in the
optimum. We charge the former to the destination side of the actual trip
and the latter to the origin side of the optimal trip. For a trip \(x,y\)
each such node lies below the first separating split and has diameter
at most \(d(x,y)/R\). There are at most \(n\) nodes on the charged side. Thus
\[
              \sum_V O_V\le2\OPT+\frac nR(\ALG+\OPT).
\]
Conditioning on ancestors gives \(\E A_V\le\alpha\E O_V\). Hence
\[
 \E\ALG\le 2\alpha\left(2\OPT+\frac nR(\E\ALG+\OPT)\right).
\]
As \(\alpha n/R\le1/64\), this yields
\(\E\ALG\le5\alpha\OPT\le2^{40}K\OPT\). The recursion has fewer than
\(2n\) nodes. All operations before rounding use only input distances,
sums, differences, scaling and comparisons of polynomial bit complexity
on rational input.
\end{proof}

\subsection{Only server locations need to be known}\label{sec:project}

The reduction of Meyerson, Nanavati and Poplawski~\cite[Theorem~4.3]{MNP}
lets us dispense with advance knowledge of the request sites. We project
each request \(x\) to a nearest \emph{initial} server location \(\bar x\),
breaking ties by a fixed site order. Even if that location is exhausted,
we give \(x\) the label returned for \(\bar x\). Thus the projected list
depends only on the input, not on earlier choices. The total projection
distance is at most \(\OPT\), by comparison with the optimal labels.
Testing those same labels on the projected list shows its optimum is
at most \(2\OPT\). A ratio \(\beta\) on the \(k\) sites therefore gives
\(1+2\beta\) on the original input by the triangle inequality. Applying
Lemma~\ref{lem:gaps} with \(n=k\) gives a ratio at most
\(1+2^{41}\ceil{\log k}\) for \(k\ge2\), proving the upper bound in
Theorem~\ref{thm:main}. The construction also works if only the server
locations have a tree metric, provided the request distances are
consistent with a metric extending it.

\section{A matching lower bound and two limits of the method}\label{sec:limits}
The star gives a lower bound for every online rule. The next two
examples concern only how we construct and analyze the partitions.

\subsection{The uniform metric}
The argument of Meyerson, Nanavati and Poplawski~\cite{MNP} extends
the opening example to an arbitrary number of occupied leaves.

\begin{proposition}\label{prop:star}
For any integer \(k\ge 1\), take a star with \(k+1\) spokes of length \(1/2\)
and a server at each of \(k\) leaves. For every randomized online rule there is
a fixed request list with \(\OPT=1\) and expected cost at least
\(\mathcal H_k=\sum_{r=1}^k 1/r\).
\end{proposition}
\begin{proof}
The list starts at the empty leaf and continues with the first \(k-1\)
sites of a uniform permutation of the occupied leaves. The first answer
must cost one. Offline, assigning it to the omitted leaf makes every
later answer free. When \(r\ge2\) leaves of the permutation remain
unseen, only \(r-1\) labels remain unused. Even given the algorithm's
coins and the observed prefix, the next leaf is uniform among the \(r\).
Its expected cost is at least \(1/r\). Summing gives the claimed bound
on average over lists, so some fixed list attains at least that much.
\end{proof}

Since \(\mathcal H_k\ge\ln(k+1)\), this completes
Theorem~\ref{thm:main}. If every site must be occupied, give the extra
leaf a server and request it twice at the start. The two answers together
cost at least one. The same argument then gives \(\mathcal H_k\) on
\(k+1\) occupied sites.

\subsection{Why the work needs deadlines}\label{sec:uniform}

Why not spread each job uniformly over its window and add the rates?
Every job would meet its deadline. But many windows of different lengths
can overlap on a short edge, costing a second logarithm on a single pair.

Fix an integer \(h\ge2\) and put \(t=2^h\). From a root site at depth
zero run a path through \(v_{h-1},\ldots,v_0\), where \(v_j\) has depth
\(t-2^j\), to a site \(z\) at depth \(t+1\). At each \(v_j\) attach
\(2^j\) site leaves by unit edges. Attach a separate unit leaf to the
root to normalize the minimum distance. Then \(n=2^h+2\), \(K=h+1\),
and \(s(v_j)=2^{j+1}\). Along the continuation toward \(z\), every outgoing
path mark at a \(v_j\) has size one (whereas each side edge to a leaf at
\(v_j\) carries mark \(j+1\)).

For \(\rho=2^j\), \(0\le j<h\), the cell \([t-\rho,t)\) has \(q=j+1\)
on the path to \(z\). All these jobs start at \(t\). Their levels
\(G_j=2^j p(j+1)\) are distinct. Uniform service puts rate \(p(j+1)\)
on the entire segment \([t,t+1]\) of edge \(v_0z\). The edge is
therefore marked at \(G_j\) with probability at least \(2^{-j}\).
For the unit leaf \(y\) at \(v_0\) this gives
\[
 \E\sum_H H I_H(y,z)
       \ge\sum_{j=0}^{h-1}p(j+1)
       \ge\sum_{j=0}^{h-1}\sqrt{K(j+1)}=\Omega(K^2).
\]
This pair can occur in an optimum. With a server and one request per
site, move the request at \(z\) to \(y\). Sending the excess at \(y\)
to \(z\) costs three. The triangle inequality along the chain of
assignments from the excess to the deficit gives the reverse bound.
The schedule in Lemma~\ref{lem:edf} can defer the longer jobs even
though their windows all contain the same unit segment.

\subsection{A sharp obstruction on expanders}\label{sec:expander}

The preceding example rules out one schedule. On some bounded-degree
expanders no choice of nested partitions can give both tree estimates.
Let \(n=2^K\). Consider random nested partitions with a single root, consecutive
dyadic levels down to \(1/4\) and pre-split diameters at most \(8H\).

In every realization we require each pre-split part \(V\) to admit, for every
dyadic \(1/2\le r\le8H\), a cover by \(M_r\) balls of radius \(r\) satisfying
\begin{equation}\label{eq:cover}
 \log M_r\le A\left(1+\log_+(H/r)+H^2/(Kr^2)\right)
\end{equation}
for an absolute \(A\ge1\). In particular a bound on the size of a
maximal separated net suffices, since such a net covers \(V\).

\begin{theorem}\label{thm:obstruction}
For each fixed \(A\ge1\) and all sufficiently large \(K\) there are
connected unit-edge graphs
of maximum degree at most \(64\) on \(2^K\) vertices with the following
property. In the shortest-path metric, every such hierarchy satisfying
\eqref{eq:cover} has a fixed edge \(xy\) with
\begin{equation}\label{eq:obstruction}
         \E\sum_H H I_H(x,y)\ \ge\ \frac{c_A}{256}K^2,
         \qquad c_A=\frac{1}{256\sqrt A}.
\end{equation}
The same conclusion holds with \(c_A\) replaced by \(2^{-29}\) if
\eqref{eq:cover} is replaced by the bound \(C^2\le2^{26}H\) for
covering nets with parameters \eqref{eq:params}. On these graphs the
order \(K^2\) is attainable for both requirements.
\end{theorem}
\begin{proof}
\emph{Expansion at bounded degree.}
We start with 32 independent uniform permutations of the vertices,
joining each vertex to its images by undirected unit edges and erasing
loops and duplicates. We seek more than \(s/2\) outside neighbors for
every set of size \(1\le s\le n/2\). If a set fails this test, enlarging
it by \(\lfloor s/2\rfloor\) vertices suffices to contain all its images.
For a fixed set and enlargement, sampling without replacement bounds
the probability by \((3s/(2n))^{32s}\). There are at most
\((3n/s)^s(6n/s)^{s/2}\) choices, by \(\binom nu\le(en/u)^u\) and
monotonicity of the latter bound on \([0,n]\) with value one at zero.
The failure probability at size \(s\) is therefore at most
\[
 \left[3\sqrt6\,(3/2)^{32}(s/n)^{32-3/2}\right]^s
 \le\left[6\sqrt{12}\,(3/4)^{32}\right]^s <4^{-s}.
\]
The sum is less than one. We fix the first successful tuple in
lexicographic order. Expansion implies connectivity. Each permutation
contributes at most two neighbors per vertex, one image and one
preimage. In total there are at most \(32n\) edges.

\emph{When no part can contain a majority.}
Let \(r\) be the largest dyadic number at most \(K/32\), so \(r>K/64\).
A ball of radius \(r\) contains at most \(65^r\le2^{K/4}\) vertices
by counting walks with a stay-put option. A part of size greater than
\(n/2\) therefore requires \(\log M_r>3K/4-1\). If \(8H<r\) even one
ball would cover the part by diameter, an impossibility. Otherwise,
for \(H\le c_AK^2\), \eqref{eq:cover} gives
\[
 \log M_r\le A\left(1+\log_+(64c_AK)+4096c_A^2K\right)<K/2
\]
for all sufficiently large \(K\) at fixed \(A\). The last linear term
including its factor \(A\) is \(K/16\). Alternatively, for the price
condition, the radius \(r\) occurs in \eqref{eq:params} and
\[
               K^2/4<32r\log M_r\le C^2\le2^{26}H.
\]
This rules out a large part at \(H\le2^{-29}K^2\).

\emph{Choosing an edge before sampling the hierarchy.}
Write \(c\) for the applicable constant. The top level must exceed
\(cK^2\) to accommodate the root. At the largest dyadic \(H\le cK^2\)
every part already has size at most \(n/2\) before the split. Summing
the neighbor bound over parts counts at least \(n/4\) crossing edges,
allowing two counts per edge. Averaging over the partitions and then
over edges, some fixed edge is separated with probability at least
\(1/128\). It stays separated after the split. Since \(H>cK^2/2\),
that term alone proves \eqref{eq:obstruction}.

\emph{One split suffices for the upper bound.}
A ball grows by a factor greater than \(3/2\) per step until it contains
more than half the vertices. Any two such balls intersect, so the
diameter \(D_0\) is \(O(K)\). Take the smallest dyadic
\(H_0\ge K D_0\) as the top level and split directly into singletons,
then retain them. At the root, \(r\ge D_0\) needs one center. For
\(r<D_0\), \(H_0^2/(Kr^2)\ge K\), which suffices for all \(n\) sites.
Thus \eqref{eq:cover} holds even with \(A=1\). The same estimates give
\eqref{eq:net} at the root and in every singleton. The calculation in
Lemma~\ref{lem:range} now gives the price condition. The total separation
charge is at most \(2H_0=O(K^2)\) on every edge.
\end{proof}

On a tree a cut forced by the service of a job on an ancestor segment
breaks the unique route through that segment. A graph may have other
routes. Theorem~\ref{thm:obstruction} rules out recovering both tree
estimates on general metrics even by a different choice of partitions.
The obstruction concerns the partition method. It gives no
superlogarithmic lower bound for online matching itself.

\section{Scope of the finite checks}\label{sec:checks}

The four-leaf star is small enough to compute the cost of the rule
exactly. The companion program \texttt{verify.py} enumerates the joint
edge deletion patterns under shared shifts and the relevant local orders
with their exact probabilities. For the list \(d,a,b\) the continuous rule
on the four known sites, before optional nearest-site projection, has
expected cost \(11/6\).

The program uses integer and rational arithmetic. On small instances it
checks service windows, common path prefixes, rank and greedy-net packing
estimates, and a one-coordinate price integral on the affine pieces of a
four-label example. It compares nested updates with direct completion and
computes a minimum-cost injection independently. Further tests cover small
meshes, selected fixed orders, nearest-site projection, the overlapping
windows of Section~\ref{sec:uniform} and numerical inequalities in the
expander argument. On a five-site path with two large gaps it checks both
routing inequalities for every list of length at most four and every
feasible injection into four fixed labels.

\subsection*{Formalization}
The accompanying Lean 4 archive \texttt{TreeMetricOnlineMatching}
formalizes the numbered statements of this paper. For the algorithm of
Theorem~\ref{thm:main}, it relates the server chosen on each request
prefix to the choice made by the implementation on the same random tape.
The competitive bound is for real distances. The bit bound concerns exact
rational inputs and uses the charges for list and table scans specified
in the archive's cost model.

\section*{Author contributions and use of AI}
Qian Peng and Peiwei Wu conceived the research program, formulated the algorithmic framework and proof strategy, reviewed and revised the manuscript and the Lean 4 formalization scope, and take responsibility for the content of the paper. AI tools (Antigravity and Codex) assisted with proof exploration, Lean 4 formalization, verification scripting, and manuscript preparation.

\end{document}